\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Path lengths in optimal branched transportation},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title{Path lengths in optimal branched transportation}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H^1}
\newcommand{\E}{\mathcal E}

\newcommand{\Expect}{\mathbf E}
\begin{document}
\begin{abstract}
For every $d\ge2$ and $0<\alpha<1$, we construct separated compactly supported single-source marginals for which every optimal traffic plan has essentially unbounded path length, whereas the support diameter bounds the length in dimension one. For mutually singular compactly supported probability marginals, every finite-energy optimum has a strong moment of order $1/[\alpha(1-\alpha)]$. If one marginal is a point mass and $d\ge2$, the length has a stretched exponential moment of sharp order $d/(d-1)$.
\end{abstract}
\maketitle

\section{Introduction}
Branched transportation differs from classical mass transportation in that the price of moving a unit of mass decreases when the route is shared with other mass. The concave energy of Gilbert--Steiner networks thus favors common trunks and subsequent branching. The traffic-plan framework developed by Bernot, Caselles and Morel \cite{BCM} accommodates networks with infinitely many terminal points and permits optimization over whole path distributions. Their Problem~15.13 asks whether lengths in an optimal plan between compactly supported marginals are essentially bounded. Prouff renewed the question in \cite[Section~2.1, Eq.~(3)]{Tep}, asking also for higher moments: finite energy alone controls the first moment, and the challenge is to obtain more decay in the length distribution without destroying optimality. Marchese and Massaccesi \cite{MM} constructed optimal networks with infinitely many branch points in Hilbert space. While that phenomenon need not entail long paths, the question about lengths concerns whether an optimal network can contain an increasingly long itinerary inside a fixed bounded region. In the single-source case, rapidly decreasing side masses can enforce successive small changes in the direction of a trunk. We use this mechanism to construct a separated configuration with unbounded lengths in all optima, and determine quantitative integrability under general and single-source marginals.

A traffic plan is a finite positive measure $P$ on $1$-Lipschitz paths $\gamma:[0,\infty)\to\R^d$ with prescribed start and terminal distributions (the terminal point is the limit at infinity). Write $|\gamma|$ for the trajectory, $\ell(\gamma)$ for its length, and
\[
\theta_P(x)=P\{\gamma:x\in|\gamma|\},\qquad
\E(P)=\int\int_\gamma \theta_P(x)^{\alpha-1}\,ds\,dP(\gamma)
\]
where the inner integral counts traversals with multiplicity, and the weight at zero multiplicity is infinite. We assume $0<\alpha<1$. Scaling all masses by $c>0$ scales cost by $c^\alpha$.

\begin{theorem}\label{thm:unbounded}
For every $d\ge2$ and $0<\alpha<1$ there exist compactly supported probability marginals $\mu^-=\delta_o$, $\mu^+$ countably atomic, with supports at positive distance, such that the minimal cost is finite and, for every optimal traffic plan, $P\{\ell>L\}>0$ for each finite $L$. In dimension one, every optimal finite-cost traffic plan has path length at most the diameter of the union of the two supports, almost surely.
\end{theorem}
The failure of uniform length bounds does not preclude strong integrability. The next result identifies a quantitative power moment for arbitrary mutually singular marginals, and a sharp stretched exponential order for a single source or sink.
\begin{theorem}\label{thm:moments}
Let $P$ be an optimal traffic plan of finite energy $E$ between mutually singular compactly supported probability marginals, and let $D$ be the diameter of the union of their supports. Then
\[
\int\ell^{1/[\alpha(1-\alpha)]}\,dP
\le C_\alpha D^{1/(1-\alpha)}E^{1/\alpha}.
\]
If one of the marginals is a point mass and $d\ge2$, $D>0$, then
\[
\int\exp\left(c_d(\alpha\ell/D)^{d/(d-1)}\right)dP
\le e(1+E/D).
\]
For each $d\ge2$ and $\alpha$, there exist fixed separated compactly supported single-source marginals for which every optimal plan satisfies $\int e^{c\ell^s}dP=\infty$ for all $c>0$ and $s>d/(d-1)$.
\end{theorem}

The finite-tree comparison, cycle removal and common-prefix structure belong to the traffic-plan framework \cite{BCM}. Our quantitative estimates combine measurable arc selection with estimates tracking the loss of multiplicity on deleted paths. The dimension-dependent exponent in the single-source assertion is sharp; determination of the optimal general multisource moment exponent and the best constant in the exponential estimate is left for future work.

Section~\ref{sec:setup} prepares the measurable simple-arc and finite-tree reductions. Section~\ref{sec:insert} develops a quantitative insertion lemma. Section~\ref{sec:spiral} applies it to a compact spiral and shows rigidity in every optimal plan. Section~\ref{sec:moment} proves the general moment estimate using shared spatial cuts, while Section~\ref{sec:exp} obtains stronger tails from common prefixes and packing of accumulated costs. Section~\ref{sec:sharp} proves that the single-source exponent cannot be increased.

\section{Traffic plans, simple arcs and finite trees}\label{sec:setup}
\subsection{Rectifiable carrier and measurable arc selection}
\begin{lemma}[Measurable simple-arc reduction]\label{lem:arcs}
A finite-energy plan has a countably rectifiable carrier and permits a measurable shortest-arc selection within the original trajectories without increasing cost. For an optimum, almost every original trajectory is simple after stops are removed.
\end{lemma}
\begin{proof}
Finite energy implies finite average length, since $\theta_P$ is bounded by the total mass. Discard the null set of infinite-length paths and use the arclength parametrization stopped at the endpoint, or the constant-speed parametrization on $[0,1]$. These operations are measurable by using variation sums on rational partitions and the generalized inverse of cumulative arclength. Adding a terminal point reached only at infinity affects point multiplicity on at most countably many terminal atoms, hence not arclength integrals. We use compact trajectories. The relation of a point to a compact trajectory is closed in the uniform topology, giving measurable multiplicities.

There exists a countable union $S$ of rectifiable curves containing almost all the arclength of almost every path: sample countably many independent paths from the normalized plan. Each fixed point of positive multiplicity is covered almost surely. Tonelli applied to the average arclength measure, which assigns zero mass to the zero-multiplicity set by finite energy, yields one such sample. Then $\sigma=\HH|_S$ is sigma-finite, and
\begin{equation}\label{eq:energy}
\E(P)\ge\int_S\theta_P^\alpha\,d\sigma .
\end{equation}
Indeed the arclength measure counting traversals dominates Hausdorff length of the trajectory, and averaging the latter has density $\theta_P$. Equality holds when almost every path is a simple arc or constant, after removing stops. We may add any countable family of rectifiable curves to $S$.

For each trajectory one can measurably select a shortest path inside it with the same endpoints. More precisely, partition the original paths according to integer upper bounds $k$ on the norm of the initial position and the Lipschitz constant in the constant-speed parametrization. The resulting path spaces are compact by Arzel\`a--Ascoli. In the compact product of such a space with $[0,k]$, impose the closed constraints
\[
\operatorname{Lip}\eta\le c,\qquad |\eta|\subset|\gamma|,\qquad
\eta(0)=\gamma(0),\quad\eta(1)=\gamma(1).
\]
The minimum over $c$ is the shortest length (constant-speed parametrization realizes it). The infimum of $c$ with the additional constraint that the path pair belongs to any fixed closed subset has closed sublevel sets as a function of $\gamma$, by compact projection. Thus whether the set of minimizing path pairs meets a fixed closed set is a Borel condition. Choose successive first members of finite closed covers of diameter tending to zero, whose intersection with the prior choices still contains a minimizer. The nested intersections produce a Borel minimizing selection. Except for constant paths, shortest paths are simple after removing stops, since a positive-length loop can be deleted.

The plan $Q$ obtained from these selections has $\theta_Q\le\theta_P$, and
\[
\E(Q)=\int_S\theta_Q^\alpha\,d\sigma
\le\int_S\theta_P^\alpha\,d\sigma\le\E(P).
\]
For an optimal $P$ all inequalities are equalities. The last equality, and positivity of the weight almost everywhere for arclength, imply that the original traversal arclength measure equals the average uncounted trajectory length measure. Hence almost every original path is simple or constant after removing stops.
\end{proof}

Furthermore an optimal plan stays in the compact convex hull $C$ of the supports almost surely. Orthogonal projection $\pi$ onto $C$ does not increase speed, and its new multiplicity at $\pi x$ is at least $\theta_P(x)$. The projection inequality
\[
|\pi x-\pi y|^2+|(x-\pi x)-(y-\pi y)|^2\le |x-y|^2
\]
implies strict decrease of speed on a positive-arclength portion of any path leaving $C$, since the residual travels from zero to a nonzero vector. The projected plan would have strictly lower energy if such paths had positive mass. In dimension one, a simple arc inside $C$ has length at most $D$.

\subsection{The finite-tree comparison}
Suppose the single source is $o$ and terminal points $x_1,\ldots,x_n$ have positive masses $m_i$. Consider abstract rooted binary trees with one outgoing root edge, labeled leaves, and arbitrary Euclidean positions for internal vertices. Zero-length edges and coincident internal vertices are permitted. For each edge $e$, let $s_e$ be its total descendant mass, and denote the minimal cost
\[
A_n=\min\sum_e s_e^\alpha|a_e-b_e|
\]
over these trees. There are finitely many labeled binary tree topologies. On each, the energy is continuous in the internal vertex positions. Orthogonal projection onto the compact convex hull of $\{o,x_1,\ldots,x_n\}$ is $1$-Lipschitz and therefore cannot increase any edge length. Each topology attains a minimum by compactness; minimizing over this finite collection yields $A_n$. Routing along the tree gives a traffic plan of cost no greater than the displayed nominal cost, even if physical edges overlap.

Conversely let $\gamma_i$ be any finite family of finite-length trajectories joining $o$ to $x_i$. Set $K=\bigcup_i|\gamma_i|$, $\theta=\sum_i m_i1_{|\gamma_i|}$ and $F=\int_K\theta^\alpha\,d\HH$. In $K$ use the length weight $w=\theta^{\alpha-1}$; the finite union of closed trajectories implies that $\theta$ is upper semicontinuous and $w$ lower semicontinuous, bounded above and below by positive constants. Weighted shortest paths exist: constant-speed parametrization with an ordinary length parameter bounded above by the minimizing cost divided by the positive lower bound for $w$ gives a compact minimizing sequence. Its limiting weighted cost is bounded by the liminf by Fatou and lower semicontinuity, since the actual speed is at most the limit length parameter. A shortest path is an arc after stops are removed.

Add shortest paths from the root to each terminal in succession, maintaining that the tree route to each point of the old tree is shortest in $K$. If the endpoint lies on the old tree, just mark it; otherwise keep the tail of a shortest path after its last contact with the old tree and substitute the equally short old tree route for the prefix. This adds a simple arc meeting the old tree only at its attachment point. Subpaths of shortest paths are shortest, so the invariant holds and a finite topological tree $T\subset K$ is obtained. With $\theta'$ its terminal routing multiplicity, weighted shortestness gives
\[
\int_K w\theta'\,d\HH\le\int_K w\theta\,d\HH=F.
\]
Here the original path for each terminal admits an arc within its trajectory whose weighted length is at most the uncounted trajectory integral. Concavity gives
\[
u^\alpha\le(1-\alpha)\theta^\alpha+\alpha wu\quad(u\ge0),
\]
with the full first term as slack when $u=0$. Integrating, using $\theta'=0$ off $T$, gives
\[
F-\int_K(\theta')^\alpha\,d\HH\ge(1-\alpha)\int_{K\setminus T}\theta^\alpha\,d\HH.
\]
Subdivide at attachment points and labels, introduce zero-length leaf edges for internal labels and binary unfoldings of higher-degree vertices, and suppress unlabeled unary vertices. The resulting abstract tree has edge lengths $\ell_e$. Straighten each edge to its chord, obtaining nominal cost $B$. Writing $m_*=\min_i m_i$ yields the quantitative inequality
\begin{equation}\label{eq:treegap}
F-A_n\ge
(1-\alpha)m_*^\alpha\HH(K\setminus T)
+m_*^\alpha\sum_e(\ell_e-|a_e-b_e|)
+(B-A_n).
\end{equation}
Every term is nonnegative. Every point of $K$ lies at distance at most $\HH(K\setminus T)$ from $T$: an original path segment to its first contact with $T$ contains a connected subset joining those points. If an arc has length $l$ and chord length $\ell_0$, each point of it is at distance at most $\sqrt{l^2-\ell_0^2}/2$ from the chord segment. Indeed for the two distances $l_1,l_2$ to the endpoints, their sum is at most $l$; the point dividing the chord in the ratio $l_1:l_2$ has squared distance from the given point equal to $l_1 l_2(1-\ell_0^2/(l_1+l_2)^2)\le(l^2-\ell_0^2)/4$. The zero-length case is trivial.

For a general single-source traffic plan with countable atomic terminals, sample independently one path from each terminal's conditional law. For the first $n$ let $\theta_n=\sum_{i\le n}m_i1_{|\gamma_i|}$ and $F_n=\int_S\theta_n^\alpha\,d\sigma$. The countable collection lies almost everywhere in $S$ in arclength and may be added to it. For each point Jensen and $\Expect\theta_n\le\theta_P$ imply
\begin{equation}\label{eq:sampling}
\Expect F_n\le \int_S\theta_P^\alpha\,d\sigma\le\E(P).
\end{equation}
Taking all samples at once and using monotone convergence also gives $\Expect\lim_n F_n\le\E(P)$. Combining the energy inequality \eqref{eq:energy} with \eqref{eq:treegap} proves that the minimum for a finite atomic problem is $A_n$, and every plan for the countable problem has cost at least each finite-prefix minimum $A_n$.

\section{A quantitative insertion lemma}\label{sec:insert}
We next give a quantitative comparison for attaching one new small terminal to a finite optimal tree. The comb-insertion estimate will govern both the infinite-length spiral and the multiscale grid. A strong separation of successive masses preserves the preferred ordering even if the branch positions of a competitor can move.
Consider distinct points $x_0=o,\,x_1,\,x_2,\,\ldots$ in a set of diameter at most four, and increasing integers $k_i\ge1024+i$. Write $d_i=|x_i-x_{i-1}|$, $u_i=(x_i-x_{i-1})/d_i$. Suppose $d_i\le1/2$, $u_i\cdot u_{i+1}\ge1/2$ and
\begin{equation}\label{eq:spacing}
\operatorname{dist}\left(x_{n+1},\bigcup_{i=1}^{n-1}[x_{i-1},x_i]\right)
\ge d_{n+1}+\frac1{2k_{n+1}},
\end{equation}
where the empty union is at infinite distance. Put $m_1=1$, $Q_i=4096k_i^2$, and choose
\begin{equation}\label{eq:mass}
0<m_i/m_{i-1}\le Q_i^{-1/\min(\alpha,1-\alpha)}\qquad(i\ge2).
\end{equation}

\begin{lemma}\label{lem:insert}
For each $n$ the unique minimizing labeled binary topology (up to sibling order) is the comb, which separates leaves $1,\ldots,n-1$ in sequence, with branch positions exactly $x_1,\ldots,x_{n-1}$. Let $S_i=\sum_{j=i}^n m_j$. Its value is $A_n=\sum_{i=1}^n S_i^\alpha d_i$. Any other topology has cost at least $A_n+m_n^\alpha/(8k_n)$, and on the comb, with branch positions $z_i$, the cost is at least
\begin{equation}\label{eq:comb}
A_n+\frac{m_n^\alpha}{4}\sum_{i<n}|z_i-x_i|.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Comb stability.} For the comb set $z_0=x_0,z_n=x_n$. Its objective is
\[
\sum_{i=1}^n S_i^\alpha |z_i-z_{i-1}|+
\sum_{i<n}m_i^\alpha |z_i-x_i|.
\]
Supporting the trunk lengths with the vectors $u_i$ and collecting the terms at the branch positions shows that the excess over the stated $A_n$ is at least $\sum_{i<n}\eta_i|z_i-x_i|$, where
\[
\eta_i=m_i^\alpha-|S_i^\alpha u_i-S_{i+1}^\alpha u_{i+1}|.
\]
We prove simultaneously that $\eta_i\ge m_n^\alpha/4$ and that other topologies satisfy the claimed gap. Both are vacuous for $n=1$.

\emph{Insertion and mass gap.} Insert the next leaf, writing $k=k_{n+1}$, $Q=4096k^2$, $t=m_{n+1}$, $m=m_n$, $\omega=t^\alpha$. By \eqref{eq:mass}, $\omega/m^\alpha\le1/Q$ and $(t/m)^{1-\alpha}\le1/Q$. Each old $\eta_i$ decreases by at most $2\omega$ by subadditivity of the power $\alpha$, so remains greater than $\omega/4$. For the new branch, let $a=(m+t)^\alpha$ and $c=u_n\cdot u_{n+1}\ge1/2$. The square-root upper tangent inequality, followed by concavity of the power, gives
\[
|au_n-\omega u_{n+1}|
\le a-c\omega+\omega^2/(2a)
\le m^\alpha+\omega/Q-\omega/2+\omega/(2Q).
\]
Hence the new $\eta_n>\omega/4$, proving \eqref{eq:comb} for the extended comb.

\emph{Exclusion of other topologies.} Let $\ell_1=d_{n+1}$, $\delta=1/(2k)$. Its value satisfies
\begin{equation}\label{eq:increment}
A_{n+1}-A_n\le\omega\ell_1+\alpha t\sum_{i\le n}S_i^{\alpha-1}d_i
\le \omega(\ell_1+4n/Q)<\omega(\ell_1+\delta/4).
\end{equation}
Suppose another topology has cost at most $A_n+B$ with $B=\omega(\ell_1+\delta/2)\le \omega$. We may restrict all positions to the convex hull. Delete the new leaf and suppress its parent $z$, concatenating the upper and lower edges to an old edge $[a,b]$ with endpoints $a,b\in\R^d$. Old edge masses and chord lengths cannot increase. More precisely the new cost is at least the old cost plus
\begin{equation}\label{eq:delete}
\omega|z-x_{n+1}|+m^\alpha(|a-z|+|z-b|-|a-b|),
\end{equation}
since the surviving descendant mass on this edge is at least $m$. As $B\le m^\alpha/Q<m^\alpha/(8k_n)$, the induction gap forces the old topology to be the comb. By \eqref{eq:comb} its total branch displacement is at most $4/Q$, and by \eqref{eq:delete} the chord detour is at most $1/Q$. The chord estimate in Section~2 gives $\operatorname{dist}(z,[a,b])\le\tfrac12\sqrt{(8+1/Q)/Q}$. Thus the distance to the corresponding old edge in its optimal position is at most
\[
4/Q+\tfrac12\sqrt{(8+1/Q)/Q}<\delta/2.
\]
If that edge is not the final trunk edge to leaf $n$, its optimal position belongs to the union in \eqref{eq:spacing}, including zero-length side leaves. Then $|z-x_{n+1}|>\ell_1+\delta/2$, contradicting \eqref{eq:delete}. Insertion into the final edge is precisely the new comb. Every other topology therefore has cost greater than $A_n+B$. Subtracting \eqref{eq:increment} gives the gap at least $\omega/(8k)$, completing induction.
\end{proof}

\section{A compact spiral and all optimal plans}\label{sec:spiral}
\subsection{A simple path of infinite length}
We work in a copy of the complex plane isometrically embedded in $\R^d$. Let, for $k\ge1024$,
\[
r_k=1+\frac{32}{k},\qquad v_{1024}=1,\qquad
v_k=v_{k-1}\frac{4k^2-1+4k\mathrm{i}}{4k^2+1}\quad (k>1024),
\]
where $\mathrm{i}=\sqrt{-1}$. Put $x_j=r_{1024+j}v_{1024+j}$ and $o=x_0$. The angle increment is $\beta_k=2\arctan(1/(2k))$, with
\[
0.99/k\le\sin\beta_k=4k/(4k^2+1)\le\beta_k\le1/k.
\]
For an edge ending at index $k=1024+j$, its component perpendicular to $v_k$ has magnitude $r_{k-1}\sin\beta_k$; hence
\[
0.99/k\le d_j\le r_{k-1}/k+32/[k(k-1)]\le6/(5k).
\]
The path lies in a set of diameter less than four and its total length is infinite.

Distance to the origin strictly decreases along every edge. Indeed
\[
r_{k-1}\cos\beta_k-r_k
=\frac{32}{k(k-1)}-\frac{2r_{k-1}}{4k^2+1}>0.
\]
The endpoint's radial vector has negative pairing with the direction of travel, and at all earlier points of that edge the pairing is still smaller. At the common vertex of two consecutive edges both radial components of travel are negative; the tangential components in the positive angular direction are at least $0.99/k$ and $0.99/(k+1)$. Dividing by the upper length bounds gives their unit direction inner product greater than $(0.99/(6/5))^2>1/2$.

We verify \eqref{eq:spacing}. Let the new endpoint's index be $K=1024+n+1$ and consider an earlier edge with terminal index $k\le K-2$. If $k\le3K/4$, monotone radius gives distance at least $r_k-r_K\ge32/(3K)$. Otherwise both of its endpoints have angular separation from $v_K$ in
\[
[1.98/K,(K-k+1)/k]\subset(0,1/2).
\]
Projecting onto the direction perpendicular to $v_K$ therefore gives for both endpoints the same sign and magnitude at least $(23/24)1.98/K$, by $\sin t\ge23t/24$ for $0\le t\le1/2$. The whole edge has that lower bound. Both estimates exceed $(6/5+1/2)/K$, as required.

\subsection{Minimality and rigidity of all sampled paths}
\begin{proposition}[Rigid approximation of the spiral]\label{prop:spiral}
For the masses and vertices specified below, the prefix plan is optimal, and for every optimum the conditional trajectories to $x_i$ have length at least $\sum_{j\le i}d_j$ almost surely.
\end{proposition}
\begin{proof}
Take $k_i=1024+i$ and equality in \eqref{eq:mass}. The total mass $M=\sum m_i$ is finite; write $M_i=\sum_{j\ge i}m_j$. Send $m_i$ from $x_0$ along the entire prefix to $x_i$. Strictly decreasing radius makes the path simple, and its cost equals
\[
A_\infty=\sum_{i\ge1}M_i^\alpha d_i=\lim_n A_n
\le\sum_{j\ge1}j m_j^\alpha<\infty
\]
by subadditivity and $d_i\le1$. The tree comparison and \eqref{eq:sampling} show that every competitor has cost at least $A_n$ for all $n$, proving optimality. Divide masses by $M$ to obtain marginals $\delta_o$ and $M^{-1}\sum_i m_i\delta_{x_i}$ with positive separated support distance at least $r_{1024}-r_{1025}$.

To prove the assertion for every optimal plan, restore total mass $M$ and conditionally sample one path $\gamma_i$ for each terminal at once. Almost surely $F_n\ge A_n$ for every $n$ and $\Expect\lim F_n\le A_\infty$, thus $\lim F_n=A_\infty$ almost surely. Monotonicity and the mass ratios give
\begin{equation}\label{eq:prefixgap}
0\le F_n-A_n\le A_\infty-A_n
\le\sum_{j>n}j m_j^\alpha
\le m_n^\alpha\frac{2(n+1)}{Q_{n+1}} .
\end{equation}
For the last estimate sum the geometric bound $m_{n+h}^\alpha\le m_n^\alpha Q_{n+1}^{-h}$. Write $\epsilon_n=2(n+1)/Q_{n+1}$, which is less than $1/(8k_n)$ and tends to zero. Using \eqref{eq:prefixgap} in \eqref{eq:treegap} for the family of first $n$ sampled trajectories shows that the straightened tree must have the comb topology by Lemma~\ref{lem:insert}. Its total branch displacement is at most $4\epsilon_n$, total arc excess at most $\epsilon_n$, and total length of trajectory points off that tree at most $\epsilon_n/(1-\alpha)$. Since paths of an optimum stay in the convex hull of diameter at most four, the chord distance estimate then gives
\[
\sup_{x\in K_n}\operatorname{dist}\!\left(x,\bigcup_{j\le n}[x_{j-1},x_j]\right)
\le\frac{\epsilon_n}{1-\alpha}+4\epsilon_n+
\frac{\sqrt{\epsilon_n(8+\epsilon_n)}}2\longrightarrow0,
\]
where $K_n=\bigcup_{i\le n}|\gamma_i|$. For each fixed $i$, this proves that its sampled trajectory is contained in the closure of the entire polygonal curve. At radii greater than one this closure is the original curve, with exactly one point at each attained radius. By continuity, travel from $x_0$ to $x_i$ must visit in order all the intermediate radii of $x_1,\ldots,x_i$, hence the length is at least $\sum_{j\le i} d_j$. This almost sure sample conclusion holds for each terminal's conditional plan. Every terminal has positive mass, and these lengths diverge. Embedding the plane isometrically into $\R^d$ leaves the comparison valid for all ambient competitors. This proves Theorem~\ref{thm:unbounded}.
\end{proof}

\section{A shared-cut estimate and the strong moment}\label{sec:moment}
For an optimal probability plan use the simple arc representation of Section~2 and $\sigma=\HH|_S$, so by \eqref{eq:energy}, $E=\int_S\theta^\alpha d\sigma$. Let $r=1/(1-\alpha)$, $p=r+1/\alpha=1/[\alpha(1-\alpha)]$. If $D=0$ or $E=0$ all path lengths vanish almost surely, so we assume both positive. For Borel $A\subset S$ denote $L_A(\gamma)=\HH(A\cap|\gamma|)$.

\begin{proposition}[Shared-cut tail bound]\label{prop:tail}
Suppose $0<\theta\le t$ on $A$ and $H=\sigma(A)<\infty$. Then
\begin{equation}\label{eq:lcl}
P\{L_A>L\}\le C_\alpha D^r\,tH\,L^{-(r+1)}\qquad(L>0).
\end{equation}
\end{proposition}
\begin{proof}
Consider $\mathcal B=\{\gamma:L\le L_A(\gamma)<2L\}$, $q=P(\mathcal B)$ and $\vartheta(x)=P\{\gamma\in\mathcal B:x\in|\gamma|\}$. The zero cases $Hq=0$ are immediate. Sample one common Poisson point family on $A$ of intensity $\sigma|_A/L$: first draw a Poisson count of mean $H/L$, then sample that many independent points from $\sigma|_A/H$. It is finite and has no repeats almost surely. For each path in $\mathcal B$ that hits at least two marks, replace the segment between its first and last marks by two straight segments through a fixed point $o$ of the convex hull. The original starting and ending points of each individual path are unchanged. This is measurable because hitting a specified mark in a compact parameter interval is closed, and a finite collection of first and last hitting times can be selected measurably; the concatenation is reparametrized by arclength.

A fixed simple arc in $\mathcal B$ has disjoint first and last portions of $A$-length $L/4$. The probability both contain a mark is $c_0=(1-e^{-1/4})^2$, and then at least $L/2$ of its $A$-length is deleted. Fix a realization of the marks. If $\xi(x)$ is the multiplicity of the deleted old segments at $x$ (irrelevant endpoints excluded), then the retained piece multiplicity is $\theta-\xi$ up to arclength-null endpoints. At each mark $z$, the mass $b_z$ that uses $z$ as a cut endpoint is at most $\vartheta(z)$. These paths all use the same added segment $[z,o]$, in either orientation. After measurable simple-arc reduction by Lemma~\ref{lem:arcs}, the rerouted plan has multiplicity $\theta_{\rm new}$ bounded on the enlarged carrier by
\[
\theta_{\rm new}\le(\theta-\xi)1_S+\sum_{z\ \mathrm{marked}} b_z1_{[z,o]} .
\]
It follows from subadditivity of $u\mapsto u^\alpha$ and $|z-o|\le D$ that
\[
\begin{aligned}
\E(P_{\rm new}) &\le \int_S (\theta-\xi)^\alpha\,d\sigma
 +\sum_{z\ \mathrm{marked}} b_z^\alpha \HH([z,o])\\
 &\le \int_S (\theta-\xi)^\alpha\,d\sigma
 +D\sum_{z\ \mathrm{marked}}\vartheta(z)^\alpha.
\end{aligned}
\]
This estimate covers overlaps of the new segments with one another and with retained pieces. Concavity and optimality imply
\[
\alpha\int_S\theta^{\alpha-1}\xi\,d\sigma
\le E-\int_S(\theta-\xi)^\alpha\,d\sigma
\le D\sum_{z\text{ marked}}\vartheta(z)^\alpha .
\]
The left integrand is zero at zero multiplicity. Taking expectation and retaining only the left contribution over $A$ yields, using the deletion probability and $\int_A\vartheta\,d\sigma\le2Lq$,
\[
\frac12 c_0\alpha t^{\alpha-1}Lq
\le \frac DL\int_A\vartheta^\alpha d\sigma
\le\frac DL H^{1-\alpha}(2Lq)^\alpha .
\]
The final estimate is Jensen for $\sigma|_A/H$. Rearrangement yields
$q\le (2^{1+\alpha}/(c_0\alpha))^r D^r t H L^{-(r+1)}$.
Summing this estimate for dyadic intervals $[2^kL,2^{k+1}L)$ proves \eqref{eq:lcl}.
\end{proof}

Take $A_j=\{2^{-j-1}<\theta\le2^{-j}\}\subset S$ and $E_j=\int_{A_j}\theta^\alpha d\sigma$, for integer $j$. Since $P$ is a probability, $A_j$ is empty for $j<0$, and $\sum_j E_j=E$. We have $\sigma(A_j)\le2^{(j+1)\alpha}E_j$, so
\begin{equation}\label{eq:levels}
P\{L_{A_j}>x\}\le C_\alpha D^r 2^{-j(1-\alpha)}
E_j x^{-(r+1)} .
\end{equation}
For arbitrary integer $J$ set $L_J=2E\,2^{\alpha J}$. The entire network portion where $\theta>2^{-J}$ has length at most $E2^{\alpha J}=L_J/2$. A simple arc traverses it at most once. Thus $\ell>L_J$ forces $\sum_{j\ge J}L_{A_j}>L_J/2$ except on a null set. Let $\rho=2^{-(1-\alpha)/(2(r+1))}$. At least one $j\ge J$ then has
\[
L_{A_j}>\tfrac12(1-\rho)\rho^{j-J}L_J .
\]
Using \eqref{eq:levels} on their union and $p-(r+1)=(1-\alpha)/\alpha$ gives
\[
L_J^p P\{\ell>L_J\}
\le C_\alpha D^r E^{(1-\alpha)/\alpha}
\sum_{j\ge J}2^{-(1-\alpha)(j-J)/2}E_j .
\]
Summing over all integer $J$ and interchanging the nonnegative summations bounds the right side by $C_\alpha D^r E^{1/\alpha}$, since $\sum_j E_j=E$. The dyadic grouping $(L_J,L_{J+1}]$ and ratio $L_{J+1}/L_J=2^\alpha$ show that the sum on the left, multiplied by $2^{\alpha p}$, dominates $\int\ell^p\,dP$. This establishes the strong moment bound in Theorem~\ref{thm:moments}.

\section{The single-source exponential estimate}\label{sec:exp}
For a single source, shared branches have common prefixes. This permits the accumulated cost along a path to be compared with Euclidean separation; packing these points strengthens the polynomial tail estimate of Section~\ref{sec:moment} to the stretched exponential estimate.
\subsection{Common prefixes and rerouting}
\begin{lemma}[Common-prefix rerouting]\label{lem:prefix}
For a single-source optimum, almost every path has the common-prefix property at almost every arclength point. With accumulated cost $I(s)$ defined below, the estimate \eqref{eq:prefix} holds for almost every $s$ and all $0\le t<s$.
\end{lemma}
\begin{proof}
Assume the source is a point, with finite-energy optimal probability plan. On the carrier $S$ of the simple arcs fix $x$ with $b=\theta(x)>0$. The conditional law of paths passing through $x$ has prefixes from the source to $x$. Replace all these prefixes by the same random prefix $\eta$, drawn from that conditional prefix distribution, leaving the tails and other paths unchanged. Let $v$ be the total retained point multiplicity counted by the retained pieces. The sum of multiplicities in this competitor before any further arc reduction is $v+b1_{|\eta|}$, whose expectation equals $\theta$ (endpoints do not matter for $\sigma$). Measurably shorten each concatenated path within its own trajectory by the selection in Section~2. The new simple-arc multiplicity is bounded above by the sum of piece multiplicities, hence optimality gives for almost every sampled prefix
\[
E\le\int_S (v+b1_{|\eta|})^\alpha\,d\sigma.
\]
Its expectation is at most $E$ by Jensen, forcing equality; strict concavity forces $1_{|\eta|}$ to be constant almost surely at $\sigma$-almost every point. Two independent prefixes therefore differ only in a length-zero subset almost surely, and each lies in $S$ in arclength. Two compact simple arcs with the same endpoints that differ as sets would have a nonempty relative open subarc of positive length in their difference; hence they have the same trajectory and arclength ordering almost surely. At the source take the empty prefix.

This conclusion is valid along almost every path at almost every arclength point. Indeed the first hitting time of a fixed point and the compact prefix trajectory are Borel by the compact-interval hitting condition and continuity. For a pair of paths, the relation that they both pass through $x$ but their prefixes have positive Hausdorff distance is Borel. Integrating in the second path gives the measurable bad-prefix test for the first path and $x$. Tonelli over $\sigma$ and the first path upgrades the fixed-point assertion to the desired almost-everywhere assertion.

For an arclength-parametrized typical path define
\[
I(s)=\int_0^s\theta(\gamma(v))^{\alpha-1}\,dv,\qquad I_*=I(\ell).
\]
Then $I$ is absolutely continuous, $I'\ge1$, $I_*<\infty$ almost surely and $\int I_*\,dP=E$. At almost every $s$ the common-prefix property holds and $I'(s)=b^{\alpha-1}$, $b=\theta(\gamma(s))>0$. For any $0\le t<s$, redirect all $b$ units of mass passing through $\gamma(s)$ by replacing their common prefix piece $[t,s]$ by its chord. The deleted mass on the simple arc is exactly $b$; the saving is at least $\alpha b(I(s)-I(t))$ by the same concavity and retained-piece comparison as in the shared-cut estimate, and the chord costs at most $b^\alpha |\gamma(s)-\gamma(t)|$. Thus
\begin{equation}\label{eq:prefix}
|\gamma(s)-\gamma(t)|\ge \alpha\frac{I(s)-I(t)}{I'(s)}\qquad(0\le t<s)
\end{equation}
for almost every $s$ simultaneously for all such $t$. The rerouting modifies just the subcollection passing through $\gamma(s)$, so the prefix agreement is used at $s$.
\end{proof}

\subsection{Packing the accumulated cost levels}
The portion with $I<D$ has length at most $D$ since $I'\ge1$. For each $k\ge0$ let $a_k$ be the length of the portion $2^kD\le I<2^{k+1}D$. If $a_k>0$, the absolute continuity and monotonicity of $I$ imply $\int_{\{2^kD\le I<2^{k+1}D\}} I'(s)\,ds\le 2^kD$. By Chebyshev's inequality the subset of the layer where $I'(s)\le 2^{k+1}D/a_k$ has measure at least $a_k/2>0$. Lemma~\ref{lem:prefix} therefore permits choosing $s_k$ in that subset where \eqref{eq:prefix} holds for every earlier arclength parameter. Taking $t=0$ gives $a_k\le2D/\alpha$. For $i\le k-2$, \eqref{eq:prefix} at $s_k$ and $t=s_i$ gives
\[
|\gamma(s_k)-\gamma(s_i)|\ge\alpha a_k/4.
\]
Split the chosen points by parity of $k$. For any $0<u\le2D/\alpha$, the points with $a_k\ge u$ in either parity class are pairwise separated by at least $\alpha u/4$ and contained in the ball of radius $D$ about the source. Disjoint open balls of radius $\alpha u/8$ centered there give a count at most $\bigl(1+8D/(\alpha u)\bigr)^d$. Hence the $j$-th largest positive $a_k$ is at most $C_dD j^{-1/d}/\alpha$ (both parities combined). There are at most $1+\log^+(I_*/D)/\log2$ positive terms. Summation and the initial portion of length $\le D$ give
\[
\ell\le (C'_dD/\alpha)(1+\log^+(I_*/D))^{1-1/d},
\]
where $\log^+0=0$. Raising to the power $d/(d-1)$ and exponentiating with $c_d=(C'_d)^{-d/(d-1)}$ yields $e^{c_d(\alpha\ell/D)^{d/(d-1)}}\le e(1+I_*/D)$. Integrating establishes the asserted inequality. Single sinks follow by reversing paths.

\section{Sharpness of the single-source exponent}\label{sec:sharp}
\begin{proposition}[Sharpness of the exponent $d/(d-1)$]\label{prop:sharp}
For every $d\ge2$ and $0<\alpha<1$ there are separated compactly supported single-source probability marginals of finite optimal cost for which every optimum satisfies $\int e^{c\ell^s}dP=\infty$ for each $c>0$, $s>d/(d-1)$.
\end{proposition}
\begin{proof}
We construct, in every $d\ge2$, a simple polygonal itinerary in a bounded region whose prefix length overwhelms the negative logarithm of the mass assigned to that prefix, at every exponent strictly larger than $d/(d-1)$.

For $j\ge1$ let
\[
r_j=2^{-j-3}/d,\qquad N_j=2^{j^2}+1,\qquad h_j=r_j/(N_j-1).
\]
The $j$-th cube has side $r_j$, lower corner $b_1=0$ for the first cube, upper corner $c_j=b_j+r_j\boldsymbol 1$ and next lower corner $b_{j+1}=c_j+r_j e_1$. Start at $o=b_1-a_1 e_1$ and enter the first cube along the positive first-coordinate direction; connect $c_j$ to $b_{j+1}$ by the first-coordinate segment. The total route has diameter less than four, all connectors have length less than $1/2$, and the cubes converge to one point with strictly increasing first-coordinate extent.

Visit the $N_j^d$ grid vertices of the $j$-th cube by reflected lexicographic order. In dimension one visit in increasing order; for the higher-dimensional grid, traverse its successive first-coordinate layers in increasing order, visiting each layer by the previous-dimensional itinerary alternately forward and backward. A first-coordinate edge connects the layers. Since $N_j$ is odd this visits each point exactly once, starts at $b_j$ and ends at $c_j$, with first and last edges parallel to the last coordinate axis. Each step has length $h_j$, and there is no immediate reversal. Distinct grid edges meet only at common vertices.

At each right-angle turn, including the entrance and exit turns where applicable, truncate the two incident segments by $h_j/4$ each and join the new endpoints by a diagonal. Keep the intermediate straight vertices where there is no turn. Label the resulting coarse segments in the cube, its entrance and exit diagonals, and its incoming straight connector by $j$; between consecutive cubes the first exit diagonal has the old label and the following connector the new label. Labels are nondecreasing, consecutive unit directions have dot product at least $1/\sqrt2$, and every coarse segment of label $j$ has length at least $h_j/4$.

We record the separation from nonadjacent prior coarse segments. Within a cube, original grid edges not sharing endpoints are at distance at least $h_j$, and a vertex not incident to an edge is likewise at distance at least $h_j$ from it. The incoming or outgoing connector is perpendicular to the first-coordinate end face, and has the same lower bound to original edges not touching its endpoint. A turn diagonal lies within $h_j/4$ of its old vertex; diagonals at separate vertices are at distance at least $h_j/2$, and a diagonal has distance at least $3h_j/4$ from any original grid edge not incident to that vertex. Two truncated straight segments formerly incident but now nonadjacent must be separated by the intervening diagonal, giving separation at least $\sqrt2h_j/4$. A diagonal is directly adjacent to the two truncated straight segments at its own vertex. Between cubes, their separate first-coordinate intervals, including the truncated corners, retain a gap at least $r_i-h_i/4-h_{i+1}/4$ across adjacent cubes $i,i+1$. An incoming connector needs only the above endpoint estimate at each end, using the old step length, which is no smaller than the new, on the previous cube. Distinct connectors are separated by an intervening cube. These bounds prove that each coarse segment of label $j$ is at distance at least $h_j/4$ from every nonadjacent earlier coarse segment and that the route is simple.

Subdivide every coarse segment of label $j$ and length $l$ into $\lceil100l/h_j\rceil$ equal pieces. Their lengths lie in $[h_j/104,h_j/100]$, since $l\ge h_j/4$. List all resulting points sequentially as $x_0=o,x_1,\ldots$. For a step $i$ of label $j$ put
\[
k_i=1024+i+\lceil1000/h_j\rceil.
\]
These integers strictly increase, and the step directions have successive inner product at least $1/2$. At a new endpoint ignore just the current and immediately preceding step, as required for \eqref{eq:spacing}. Earlier points in the same coarse segment or its immediate predecessor have distance from the new endpoint at least the current step length plus $h_j/208$, by projection on the current direction: since $h_j$ strictly decreases with $j$, a preceding complete step of label $j'\le j$ has length at least $h_{j'}/104\ge h_j/104$. Consecutive coarse directions have inner product at least $1/\sqrt2$, or equal one within the same segment, so the preceding step contributes at least $h_j/208$ to the projection. Each prior coarse segment has at least 25 fine steps, so the considered preceding step cannot extend beyond the immediate coarse predecessor. All earlier nonadjacent coarse segments are at least $h_j/4$ distant by the preceding separation bounds. Since $1/(2k_i)\le h_j/2000$, these estimates verify \eqref{eq:spacing}. Take masses by equality in \eqref{eq:mass} and normalize by their finite sum $M$.

The closure of the route is a simple compact arc: assign the successive fine steps adjacent parameter intervals tending to one and set the endpoint at their single limit point, which is reached continuously since the tail diameter tends to zero. No finite point equals the limit point, as the first-coordinate upper extent strictly increases; thus the parametrization on the closed interval is injective. The terminal support has positive distance from $o$ since the incoming connector moves in the first-coordinate direction away from $o$ and all later parts have first coordinate at least that reached after the first step. The optimality and rigidity arguments of Section~4 through inclusion in the route closure use only the insertion lemma, simple path and increasing $Q_i$, and thus apply unchanged. Now the route closure is a simple compact arc, so every conditional terminal trajectory of an optimum must contain its unique prefix arc, and has length at least its prefix length.

Let $n_j$ be the index of the end of the exit diagonal of cube $j$. Along each original grid edge at least $h_j/2$ remains after truncation, giving
\[
L_{n_j}=\sum_{i\le n_j}d_i\ge (N_j^d-1)h_j/2
\ge r_j N_j^{d-1}/2.
\]
Both the straight pieces along each grid edge and each diagonal have at most a fixed number of fine steps; the incoming connector has at most a constant times $(N_j-1)$ steps since its length is at most twice $r_j$. The sequence $N_j$ increases at least geometrically, so $n_j\le C N_j^d$. Consequently $\log k_{n_j}\le C_d\log N_j$ and the mass prescription yields
\[
\log(M/m_{n_j})\le C_{\alpha,d}N_j^d\log N_j.
\]
Indeed the negative logarithm of the mass is the constant $1/\min(\alpha,1-\alpha)$ times the sum of $\log Q_i$ over the first $n_j$ insertions, and these integers increase. For every $s>d/(d-1)$,
\[
\frac{L_{n_j}^s}{N_j^d\log N_j}\longrightarrow\infty
\]
because $N_j=2^{j^2}+1$ whereas $r_j$ decays only geometrically. For every $c>0$, the single terminal contribution $(m_{n_j}/M)e^{cL_{n_j}^s}$ to the desired integral tends to infinity. This proves the sharpness assertion of Theorem~\ref{thm:moments}.
\end{proof}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}